\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.82in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\val}{\varphi_6}
\title{Unbounded valuations and nonregularity for a colored senary partition sequence}
\author{Sarvesh Kapre}
\date{December 12, 2026}
\hypersetup{pdftitle={Unbounded valuations and nonregularity for a colored senary partition sequence},pdfauthor={Sarvesh Kapre}}
\begin{document}
\maketitle

\begin{abstract}
Let \(S(n)\) count partitions into powers of six with six colors for parts
of size one and five for all other parts. We prove that the largest \(r\)
such that \(6^r\mid S(n)\) is unbounded, and that the resulting sequence is
not \(6\)-regular. This establishes both parts of Ulas and \.{Z}mija's
Conjecture 6.8 for \(k=6\) and \(m=1\). A common subsequence, indexed by
numbers whose senary digits are all two, supplies both conclusions.
\end{abstract}

Let
\[
H(x)=\sum_{n\ge0}S(n)x^n
    =\frac{1}{1-x}\prod_{i\ge0}(1-x^{6^i})^{-5},
\qquad
\val(a)=\max\{r:6^r\mid a\}\quad(a>0).
\]
This is the series \(H_{6,1}\) of Ulas and \.{Z}mija~\cite{uz}.
Every coefficient is positive since one may use only parts of size one.
Put \(n_t=2(6^t-1)/5\), \(f(t)=S(n_t)\), and \(g(u)=\val(f(8u))\).

\begin{theorem}
For each \(r\ge0\), there is a positive \(t\) such that \(6^r\mid f(t)\).
For every \(j\ge0\) there is a residue \(\beta_j\) modulo \(2^j\)
such that, for all sufficiently large \(u\),
\[
  g(u)\ge j+2\quad\Longleftrightarrow\quad u\equiv\beta_j\pmod{2^j}.
\]
The sequence \((\val(S(n)))_{n\ge0}\) is not \(6\)-regular.
\end{theorem}

\section{The digit operator}

Write \(B_k=1+x+\cdots+x^{k-1}\). The Euler product gives
\((1-x)^5H(x)=B_6(x)H(x^6)\).
Fix \(r\ge3\) and work in \(R=\mathbb Z/6^r\mathbb Z\).
With \(D=r+3\), there is a unique polynomial \(Q\in R[x]\) satisfying
\[
    (1-x)^5 Q=B_6^{D+1}.
\]
Indeed, \(B_6=6+(1-x)C\) and every term in the binomial expansion
has at least five factors \(1-x\) or at least \(r\) factors \(6\).
The divisor has a unit leading coefficient, giving uniqueness and
\(\deg Q\le5D\).

Define \(\Lambda_{k,d}(\sum a_i x^i)=\sum_{i\ge0}a_{ki+d}x^i\)
and \(\Lambda=\Lambda_{6,2}\). For \(\deg P\le D\),
\[
 \Lambda\left(\frac{P(x)H(x)}{(1-x)^D}\right)
     =\frac{H(x)}{(1-x)^D}\Lambda(PQ)(x).
\]
This follows by writing the input as
\(P(x)Q(x)H(x^6)/(1-x^6)^D\) and taking the factor in \(x^6\)
outside the section. Let \(T(P)=\Lambda(PQ)\) on polynomials of degree
at most \(D\). The output again has degree at most \(D\), and
\begin{equation}\label{eq:read}
 f(t)=[x^0]T^t(1-x)^D\pmod{6^r}.
\end{equation}
Indeed, the repeated sections read successive digits \(2\) and
the series \(H(x)/(1-x)^D\) has constant term one.

\section{Reduction at two and three}

The operator on the rational factors, after suppressing \(H\), sends
\(F\) to \(\Lambda(FB_6/(1-x)^5)\).
For \(p\in\{2,3\}\) let \(v=6/p\). Over \(\mathbb F_p\),
\[
 \frac{B_6(x)}{(1-x)^5}
   =\frac{B_v(x^p)}{(1-x)^{6-p}}.
\]
Given \(F=P/(1-x)^d\) with \(\deg P\le d\), put
\(e=\lceil(d+6-p)/p\rceil\). Multiply the numerator by
\((1-x)^{pe-d-(6-p)}\) to express the denominator as
\((1-x^p)^e\). Sectioning by \(p\) at digit \(2\bmod p\) leaves
a numerator of degree at most \(e-v+1\) before multiplication by
\(B_v(x)\), hence at most \(e\) afterwards. Rewrite the denominator as
\((1-x^v)^e\) by multiplying the numerator by \(B_v(x)^e\).
Sectioning by \(v\) at digit \(\lfloor2/p\rfloor\) now leaves a numerator
of degree at most \(e\) over \((1-x)^e\). The composition is \(\Lambda\).

If \(d>5\) at \(p=2\), or \(d>2\) at \(p=3\), then \(e<d\).
At or below the respective bounds the same operation stays at or below
them. Thus at most \(D\) iterations reach the subspaces represented at
denominator degrees five and two. At these degrees the respective
matrices are
\[
 M_2=\begin{pmatrix}
 0&1&1&0&0&0\\
 0&0&0&1&1&0\\
 0&1&1&0&0&0\\
 1&0&0&0&0&0\\
 0&1&1&0&0&1\\
 0&0&0&0&0&0
 \end{pmatrix},\qquad
 M_3=\begin{pmatrix}0&2&1\\0&0&0\\0&0&0\end{pmatrix}.
\]
For example, the quotient \(Q\) at degree five modulo two is
\((1+x)(1+x^4+x^{12}+x^{20}+x^{24})\). At degree two modulo three it is
\((1+2x)(1+x^9)\). For either quotient the matrix entry in row \(i\),
column \(j\), is \([x^{6i+2-j}]Q\) with negative exponents read as zero.
Direct multiplication gives \(M_2^6=M_2^2\) and \(M_3^2=0\).
Since identifying rational factors at a common denominator is injective,
writing \(L=D+2\) yields the operator congruences
\begin{equation}\label{eq:small}
    (T^4-I)T^L\equiv0\pmod2,\qquad T^L\equiv0\pmod3.
\end{equation}
In particular, \(f(t)\equiv0\pmod{3^r}\) for \(t\ge rL\).

\section{Lifting the binary bits}

Set \(U=T^8\) and \(W_s=U^{2^s}-I\). The first congruence of
\eqref{eq:small} gives \(W_0T^{2L}\equiv0\pmod4\), by squaring
\(T^4-I\) and adding twice that difference. For \(A_s=2L2^s\), induction
now gives
\[
  W_s T^{A_s}\equiv0\pmod{2^{s+2}},
  \qquad
  (W_s-2^sW_0)T^{A_s}\equiv0\pmod{2^{s+3}}.
\]
For the induction, use \(W_{s+1}=2W_s+W_s^2\) and \(A_{s+1}=2A_s\).
All the operators commute. The quadratic term after multiplying by
\(T^{2A_s}\) is divisible by \(2^{2s+4}\), and doubling the previous
error gives the second congruence at level \(s+1\).
By \eqref{eq:read}, for \(s\le r-3\) and \(t\ge A_s\),
\begin{equation}\label{eq:shift}
 f(t+8\cdot2^s)-f(t)\equiv 2^s(f(t+8)-f(t))\pmod{2^{s+3}}.
\end{equation}

\newpage
At modulus eight use the same quotient construction with \(D=6\).
It gives the matrix and input vector
\[
 M_8=\begin{pmatrix}
 6&4&1&0&0&0&0\\
 4&4&1&0&5&4&6\\
 4&4&3&0&1&4&4\\
 7&0&5&4&4&4&4\\
 3&0&7&4&4&4&7\\
 0&0&7&4&2&4&3\\
 0&0&0&0&0&0&0
 \end{pmatrix},\qquad
 v_8=(1,2,7,4,7,2,1)^{\top}.
\]
The entries follow by dividing \(B_6^7\) by \((1-x)^5\) and taking
the indicated section. Matrix multiplication gives \(M_8^{18}=M_8^2\),
\((M_8^{16}v_8)_0=4\), and \((M_8^{24}v_8)_0=0\).
Consequently \(4\mid f(t)\) and \(f(t+8)-f(t)\equiv4\pmod8\)
for every multiple \(t\ge16\) of eight.

Choose a sufficiently large multiple \(t_0\) of sixteen so that all
thresholds \(t\ge rL\) and \(t\ge A_s\) for \(0\le s\le r-3\) hold.
If the current \(f(t)\) is divisible by \(2^{s+2}\), equation
\eqref{eq:shift} allows a choice of \(t\) or \(t+8\cdot2^s\) for which
the value is divisible by \(2^{s+3}\). This takes divisibility by four
to divisibility by \(2^r\). The threshold at three is preserved by
every shift, so the final index satisfies \(6^r\mid f(t)\).

\section{Nonregularity}

For any prescribed number of levels, choose \(r\) large enough that
the three-adic condition holds at every one of those levels for all
sufficiently large \(t\). Divisibility by \(2^{j+2}\) then tests
\(g(u)\ge j+2\) at \(t=8u\).
At level zero the sole residue class is automatic from divisibility
by four. If the condition at level \(j\) holds on one residue class
modulo \(2^j\), equation \eqref{eq:shift} alternates the bit in
position \(j+2\) along that entire class in the tail.
Exactly one lift of the residue class to modulus \(2^{j+1}\) has
that bit zero. This proves the stated description by induction.

If \(g\bmod 2\) were eventually periodic with positive period \(P\),
put \(h=\nu_2(P)\). Take an arbitrarily large \(u\) in the class
\(\beta_{h+1}\) and outside its lift \(\beta_{h+2}\).
Then \(g(u)=h+3\), while \(u+P\) stays in \(\beta_h\) and leaves
\(\beta_{h+1}\), giving \(g(u+P)=h+2\). These values have opposite parity.

Let \(a(n)=\val(S(n))\). If \(a\) were \(6\)-regular, the
\(\mathbb Z\)-span of its \(6\)-kernel would have a finite generating
set~\cite{as}. Record the vector of generator values modulo two at
\(n_{8u}\). Its range is finite, so two distinct indices \(u_0<u_1\)
have equal vectors. Equality at generators implies equality for every
member of the kernel span at the same pair of arguments.
The map \(b(n)\mapsto b(6n+2)\) preserves that span, since it takes
\(a(6^\ell n+d)\) to \(a(6^{\ell+1}n+2\cdot6^\ell+d)\).
Thus equality persists after appending any number of twos.
Appending \(8u\) twos gives \(g(u_0+u)\equiv g(u_1+u)\pmod2\)
for all \(u\), the contradiction.

\paragraph{Formal verification.}
The accompanying Lean 4 proof identifies the count with the defining
Euler product and verifies unboundedness and nonregularity for that count
using only the standard axioms. The kernel checks the finite matrix
identities, and the congruence induction applies at arbitrary precision.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/colored-partitions-68}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}


\begin{thebibliography}{9}
\bibitem{uz} M. Ulas and B. \.{Z}mija,
\emph{On \(p\)-adic valuations of certain \(m\) colored \(p\)-ary
partition functions}, Ramanujan J. \textbf{55} (2021), 623--660.
\href{https://doi.org/10.1007/s11139-020-00256-z}{doi:10.1007/s11139-020-00256-z}.
\bibitem{as} J.-P. Allouche and J. Shallit,
\emph{The ring of \(k\)-regular sequences},
Theoret. Comput. Sci. \textbf{98} (1992), 163--197.
\href{https://doi.org/10.1016/0304-3975(92)90001-V}{doi:10.1016/0304-3975(92)90001-V}.
\end{thebibliography}
\end{document}